\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.86in,vmargin=0.83in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Opposite pairs and distinct partial sums in a prime field},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\begin{center}
{\LARGE\bfseries Opposite pairs and distinct partial sums\\[2pt]in a prime field\par}
\vspace{7pt}
Sarvesh Kapre \quad December 15, 2026
\end{center}

\begin{abstract}
A counterexample to Graham's rearrangement problem over a prime field
can be chosen to have sum zero without increasing its size or its
number of unpaired elements. With constructions of Lin this gives
valid orderings for all sets with at most four unpaired elements.
For a minimal obstruction with $r$ opposite pairs and $m$ unpaired
elements we obtain a determinant bound in dimension $r+m-1$.
For instance, at most five unpaired elements and size at most 21
suffice if $p>600\,917$. We also characterize when a fixed simple
cycle can be extended by two steps and give a periodic version of
the criterion.
\end{abstract}

\section{Moving the total to zero}

Let $p$ be an odd prime and $A\subseteq\mathbb F_p^\times$.
An ordering is \emph{valid} if its nonempty partial sums are distinct.
The empty list is valid. On a nonempty set of total zero, a valid
ordering traces a simple cycle from $0$ back to $0$. In general
a proper initial segment may sum to zero. We use this convention
throughout, as in \href{https://www.erdosproblems.com/475}{Erd\H os problem 475}.
Write $U(A)=\{a\in A:-a\notin A\}$ and call its elements unpaired.

\begin{theorem}\label{red}
If $A$ has no valid ordering, some $B\subseteq\mathbb F_p^\times$
with no valid ordering satisfies
\[
   \sum B=0,\qquad |B|\le |A|,\qquad |U(B)|\le |U(A)|.
\]
\end{theorem}
\begin{proof}
Put $s=\sum A$. Take $B=A$ if $s=0$. Otherwise $U=U(A)$
is nonempty because the intact pairs cancel. There exists
$u\in U$ with $v=u-s\notin U$. Indeed, translation by $-s$ has
one orbit, whereas $U$ misses $0$.

If $v=0$, delete $u$. Given a valid ordering of the remaining set,
let $V$ be the vertices of its cycle. For a nonempty cycle choose
$x\in V$ with $x+u\notin V$, using the same orbit argument.
Start the cycle at $x$, translate back to $0$, and append $u$.
The last vertex is outside $V-x$. The empty case simply gives $[u]$.

If $v\ne0$ lies outside $A$, replace $u$ by $v$. This removes one
unpaired element and introduces at most one. If $v\in A$, its
negative also lies in $A$. Replace $-v$ by $-u$. This pairs $u$
and leaves $v$ unpaired. In each replacement $x\mapsto y$ we
have $y=x-s$. The resulting set has sum zero.
Rotate a valid cycle for that set so that $y$ is last. The vertices
before that last step, including the initial $0$, are distinct.
Drop $y$ and put $x$ at the \emph{front}. The resulting nonempty
partial sums are exactly those vertices translated by $x$.
Thus any successful ordering in the reduced instance would lift.
\end{proof}

\begin{corollary}\label{four}
Every set with at most four unpaired elements has a valid ordering.
This includes $|A|\ge p-5$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{red}. At total zero the unpaired elements sum
to zero. One or two are impossible. For zero, three or four use
Lin's inverse-pair and missing-step constructions [1,2].
Every unpaired element has a different missing negative.
\end{proof}

\newpage
\section{A determinant bound sensitive to the pairs}

Fix a cap $M$ on the number of unpaired elements. Suppose there is a
counterexample under this cap at $p$. By Theorem~\ref{red} we may
choose a smallest one $B$ of total zero. Write $r$ for its number
of opposite pairs, $m=|U(B)|$ and $n=2r+m$. By Corollary~\ref{four},
$m\ge5$. Minimality here only applies to sets under the same cap.

\begin{lemma}\label{rank}
The incidence vectors of zero-sum subsets of $B$ span $\mathbb Q^n$.
\end{lemma}
\begin{proof}
Lin [3, Lemmas 9.1 and 9.3] uses a height argument for the stronger
sequencing problem. We give the version needed when smaller sets are
only known to have distinct nonempty partial sums under a cap.
Suppose a nonzero rational weight $w$ vanishes in sum on every
zero-sum subset. The total weight is zero, so both signs occur.
The zero-weight set $Z$ keeps either both or neither member of
each opposite pair. In particular $|U(Z)|\le m$.

Take a valid ordering of $Z$ by minimality. If it is nonempty,
put its first element at the very beginning of the answer and
let $T$ be its tail. Otherwise take $T$ empty. No nonempty interval
inside $T$ sums to zero, by comparison of two nonempty prefixes of
the ordering of $Z$.

Construct a list around the fixed middle $T$, filling the left
side with positive elements from the outside in and the right side
with negative elements from the outside in. At each stage consider
the remaining set, including $T$. If some signed elements remain,
remove a positive element to the left when the remaining weight is
nonnegative and a negative element to the right otherwise.
Such a sign is available. Keep the new remaining sum nonzero
whenever the new set is nonempty. Only one choice can spoil this,
namely the current residue sum. If there is just one candidate,
its removal leaves either weight of strict opposite sign or $T$,
so the requirement still holds.

Any interval meeting just one sign has nonzero weight. An interval
meeting both signs and omitting the reserved first element is
specified by exclusions $(i,j)$ from the two outside ends of the
signed blocks. The construction visits a monotone lattice path of
such pairs. Each visited nonempty remainder has nonzero residue
sum, except possibly the initial whole list. Indeed, if an element
was reserved, the initial remainder has sum its negative.
For an unvisited pair take the first step exiting the rectangle
$[0,i]\times[0,j]$. If it goes right from $(i,j')$, then $j'<j$.
The weight there is nonnegative and excluding $j-j'$ more negatives
makes it positive. An upward exit gives strictly negative weight by
the same comparison. A nonzero weight precludes a zero residue sum.
This covers every interval omitting the first element of the final
list, which is exactly validity, a contradiction.
\end{proof}

\begin{proposition}\label{size}
One has $p\le n^{n/2}/2^{n-1}$.
\end{proposition}
\begin{proof}
Choose a row basis including the all-ones row. Its integral
determinant is nonzero and divisible by $p$, because the column
of the elements of $B$ lies in its kernel modulo $p$.
Double each other row and subtract the all-ones row. Hadamard's
inequality applied to the resulting sign matrix gives the claim.
\end{proof}

\newpage
\section{Eliminating paired coordinates}

\begin{theorem}\label{project}
With $D=r+m-1$ and $q=\lfloor m^2/4\rfloor$ one has
\[
   p^2\ \le\ mD^D \left(\frac{q}{m(m-1)}\right)^{m-1}.
\]
\end{theorem}
\begin{proof}
Use the $r$ pair rows and the indicator of the $m$ unpaired
elements as the start of a row basis in Lemma~\ref{rank}.
Their supports are disjoint, nonempty sets of residue sum zero.
Within each pair subtract the second column from the first.
Expansion in the pair rows deletes the second columns and leaves
an integral matrix with unchanged absolute determinant. The first
remaining row is
\[
             (0,\ldots,0\,|\,1,\ldots,1).
\]
The remaining $D$ rows have $r$ entries from $\{-1,0,1\}$ followed
by $m$ binary entries. For a row with $h$ final ones subtract
$h/m$ times the first row over the reals. Its last $m$ coordinates
now have squared norm
\[
          h(1-h/m)^2+(m-h)(h/m)^2
            = h(m-h)/m\le q/m.
\]
Scale the last $m$ columns by $c=\sqrt{m(m-1)/q}$.
The first row now has length $c\sqrt m$ and every other row
has squared length at most $r+(m-1)=D$. The absolute determinant
has grown by $c^m$. Hadamard gives $p c^m\le c\sqrt m\,D^{D/2}$.
\end{proof}

\begin{corollary}
Let $R\ge0$ be integral. If $|A|\le 2R+5$ and $|U(A)|\le5$, then
$A$ has a valid ordering whenever
\[
                 p^2>\frac{81}{2000}(R+4)^{R+4}.
\]
\end{corollary}
\begin{proof}
Take $M=5$. A smallest obstruction has $m=5$ and $r\le R$.
Substitute $q=6$ into Theorem~\ref{project} and use monotonicity
of $D^D$ for positive integers.
\end{proof}

\noindent
The table gives integer upper bounds on a putative prime, without
rounding it down further to a prime. Its last column uses
Proposition~\ref{size} on the same total size.
\begin{center}
\begin{tabular}{r r r r}
$R$& $2R+5$ & Five unpaired & Size alone\\ \hline
4&13&824&4,248\\
5&15&3,961&40,389\\
6&17&20,124&438,870\\
7&19&107,494&5,365,612\\
8&21&600,917&72,895,829\\
9&23&3,502,348&1,089,457,290
\end{tabular}
\end{center}
\noindent
These are comparisons of the two bounds. Independent results may
eliminate entire rows. For example, Lin [3, Theorem G] gives the
zero-sum case of size 13. The table makes no assertion that any
counterexample exists below a displayed value.

For a concrete application, take a prime $p$ between $10^6$ and $2\cdot10^6$ and choose eight
opposite pairs and five further unpaired steps, with any total.
The fifth row rules out an obstruction for this input. The principle
is that each extra pair adds one coordinate to the determinant
problem, although it adds two steps to the ordering.

\newpage
\section{A criterion for appending steps}

Let a nonempty, valid zero-sum list have vertex set $V$, including
$0$, and put $W=\mathbb F_p\setminus V$. Take a cyclic word
$d_1,\ldots,d_k$ of distinct new steps with nonzero total $s$,
and assume each nonempty proper cyclic interval has nonzero sum.
This makes any $k$ successive vertices in the repeated walk distinct.

\begin{theorem}\label{period}
A rotation of the cycle followed by a rotation of the word is valid
if and only if $W$ contains a translate of the $k$ nonempty partial
sums of some rotation of the word.
\end{theorem}
\begin{proof}
Rotation at $v\in V$ translates the cycle vertices to $V-v$.
Thus the condition is necessary, with translation by $v$.
Conversely take the specified $k$ vertices in $W$. Extend the
walk backwards by periodically repeating the steps.
If all predecessors lay in $W$, looking back every $k$ steps
would give a full orbit under $-s$ inside $W$. Stop at the first
predecessor $v\in V$. The next $k$ vertices are distinct and lie in
$W$. Start the cycle at $v$, then append the corresponding rotation.
\end{proof}

\begin{corollary}
For distinct new nonzero steps $u,t$ with $u+t\ne0$, the extension
in some order works exactly when $u$ or $t$ lies in $W-W$.
It always works for $|V|\le(p+1)/2$.
\end{corollary}
\begin{proof}
The two vertices in the test differ by the second step.
Failure would exclude the four distinct residues $\pm u,\pm t$ from
$W-W$. Cauchy--Davenport gives $\min(p,2|W|-1)\le p-4$, hence
$|V|\ge(p+3)/2$.
\end{proof}

\section{A finite check and its scope}

At $p=47$ an earlier search considered $A=U\cup B$ with $|U|=4$,
$\sum U=1$, $U\cap(-U)=\varnothing$ and $B=-B$ disjoint from
$U\cup(-U)\cup\{0\}$. Require $B$ to contain
$B_0=\{\pm(1-u):u\in U\}$. There are 306 admissible choices of $U$
with $|B_0|=6$ and 1,496 with $|B_0|=8$. Each allows arbitrary
subsets of 16 or 15 further pairs, respectively. A separate verifier
enumerated this domain, checked all $69\,074\,944$ permutations
against their prescribed sets, and found the partial sums distinct
even including the initial vertex. Corollary~\ref{four} requires no
computation and has the weaker nonempty-prefix conclusion.

The \href{https://github.com/sarveshkapre/discoveries/tree/69443d52964e5c9a688dae9f628287b606f43c2b/solves/prime-field-orderings}{proof package} contains the generator, verifier
and digest of the reproducible stream. Lean checks Theorem~\ref{red},
the two-step equivalence, the periodic gap argument and the projected
row norm. The remaining arguments, Lin's inputs and finite run are
outside those checks. Kuang and Wang [4] cover sufficiently large
cardinalities. We do not resolve the unrestricted problem.

\medskip
\noindent\textbf{Sources and assistance.}\quad
[1] Z. Lin, \href{https://github.com/oscar030406/math-conjecture-blitz/blob/acd18fd8338d0d486c06b76bf417a5734298b9d5/alspach-strong-sequenceability/docs/inverse-pairs.md}{Ordering inverse pairs}.
[2] Z. Lin, \href{https://github.com/oscar030406/math-conjecture-blitz/blob/acd18fd8338d0d486c06b76bf417a5734298b9d5/alspach-strong-sequenceability/docs/three-unpaired.md}{Three unpaired elements in a cyclic group}.
[3] Z. Lin, \href{https://aixiv.online/abs/2611.03107}{Strong sequencings in finite abelian groups}, aiXiv 2611.03107.
[4] P. Kuang and Y. Wang, \href{https://arxiv.org/abs/2612.02209}{Graham's rearrangement conjecture in finite groups}.
OpenAI ChatGPT assisted the initial proofs and computation.
OpenAI Codex developed the projected bound and periodic extension,
wrote Lean proofs, checked the code and drafted the paper.
\end{document}